\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=30mm,top=29mm,bottom=30mm,headheight=14pt,headsep=7mm,footskip=13mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{booktabs,tabularx,array,enumitem}
\usepackage{fancyhdr,xcolor}
\usepackage{tikz}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[unicode,bookmarksnumbered,linktoc=all,hyperfootnotes=false]{hyperref}
\definecolor{navy}{HTML}{193F67}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
 pdftitle={Nonconvergent saturation density in r-uniform hypergraphs},
 pdfauthor={Xuanyu Cao},
 pdfsubject={Extremal combinatorics, saturation of uniform hypergraphs},
 pdfkeywords={saturation number, uniform hypergraph, saturation density, divisibility}}
\renewcommand{\subsectionmark}[1]{}
\setlist{leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\setlist[itemize]{label=\(\bullet\)}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newcommand{\sm}{\setminus}
\newcommand{\LL}{\mathcal L}
\newcommand{\MM}{\mathcal M}
\newcommand{\II}{\mathcal I}
\newcommand{\lab}[1]{\textup{(#1)}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textit{#1.}\enspace\ignorespaces}
\DeclareMathOperator{\sat}{sat}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\boldmath Nonconvergent saturation density\\[2pt]
in \(r\)-uniform hypergraphs\par}
\medskip
{\large Xuanyu Cao\par}
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\makeatletter
\renewcommand{\@makefntext}[1]{\noindent#1}
\makeatother
\footnotetext{Central China Normal University\\
  \href{mailto:2025112111@mails.ccnu.edu.cn}{\texttt{2025112111@mails.ccnu.edu.cn}}}
\endgroup

\begin{abstract}
We disprove Pikhurko's conjecture on hypergraph saturation.
For every \(r\ge3\), we construct a single \(r\)-uniform hypergraph \(F\)
for which \(\sat(n,F)\) has the largest possible order of growth,
\(\Theta(n^{r-1})\), yet \(\sat(n,F)/n^{r-1}\) does not converge.
\end{abstract}

\section{Statement and method}

All hypergraphs are finite and simple. We call an \(r\)-uniform
hypergraph an \(r\)-graph. A copy of \(F\) in \(G\) is the image of
an injective edge-preserving map. An \(r\)-graph \(G\) is
\emph{\(F\)-saturated} if it contains no copy of \(F\) but adding any
missing edge creates one. We write \(\sat(n,F)\) for the minimum number
of edges in an \(F\)-saturated \(r\)-graph on \(n\) vertices.

We write \(e(G)=|E(G)|\). In set expressions, juxtaposition denotes
union and we identify each vertex with its singleton. Thus \(A+x\)
and \(A-x\) denote the sets obtained by adding and deleting \(x\),
respectively. A clique contains every \(r\)-set on its vertices.

Pikhurko~\cite[Theorem~2.1]{pikhurko} proved that
\(\sat(n,F)=O_F(n^{r-1})\) for every fixed \(r\)-graph \(F\) with at
least one edge. He asked whether \(\sat(n,F)/n^{r-1}\) converges as
\(n\to\infty\). See \cite[Conjecture~22]{survey} for the explicit
statement of the conjecture.

For ordinary graphs, Tuza conjectured convergence
\cite[Conjecture~1]{behague}. Lu, Pan and Zhang~\cite[Theorem~1.2]{lpz}
disproved his conjecture with a \(3\)-connected graph on \(111\) vertices.
For \(n=10+28m\), their construction consists of ten universal vertices
and \(m\) disjoint cliques of order \(28\).

For each \(r\ge3\), Behague~\cite[Theorem~4]{behague} constructed a
family of at most four forbidden \(r\)-graphs for which the normalised
saturation number fails to converge. It tends to zero along an arithmetic
progression. Noting that her construction uses only three forbidden
hypergraphs when \(r=3\), she asked whether fewer than four suffice
for every \(r\)~\cite[Question~1.4]{behague-thesis}.

We show that one forbidden \(r\)-graph \(F\) suffices for every \(r\ge3\),
even with \(\sat(n,F)=\Theta(n^{r-1})\). The normalised saturation number
tends to a positive limit on one residue class and eventually exceeds
that limit by a fixed positive amount on all other classes.

\begin{theorem}\label{main}
Let \(r\ge3\) and \(s\) be integers, with \(s\ge28\) for \(r=3\)
and \(s\ge54\) for \(r\ge4\). Set \(k=r-1\) and take \(B,f\) as follows.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 & B & f\\ \hline
 r=3 & 8s+19 & (s+3)B+s+5\\
 r\ge4 & 36rs+1 & (69(r+s)+38)B+24rs+r+5
\end{array}
\]
There exists an \(r\)-graph \(F\) on \(f\) vertices for which, for all
sufficiently large \(n\),
\begin{alignat}{2}
 \sat(n,F)&=s\binom nk+O(n^{k-1})
  &&\qquad(n\equiv s\pmod B),\label{eq:upper}\\
 \sat(n,F)&\ge\left(\frac{s}{k!}+2^{-1000rf}\right)n^k
  &&\qquad(n\not\equiv s\pmod B).\label{eq:gap}
\end{alignat}
\end{theorem}

Together with Pikhurko's upper bound, Theorem~\ref{main} gives
\(\sat(n,F)=\Theta(n^{r-1})\) and
\(\liminf_{n\to\infty}\sat(n,F)/n^k=s/k!\).
For example, taking \(s=16k!\) gives a lower limit of \(16\).
The corresponding parameters are \(B=275,\ f=9\,662\) for triples
and \(B=13\,825,\ f=95\,927\,075\) for \(r=4\).
For fixed \(s\ge54\) we have \(f=O_s(r^2)\).

\topic{Idea of the proof}
For the upper bound in \eqref{eq:upper}, we follow Lu, Pan and Zhang
in taking \(s\) universal vertices and partitioning the remaining
vertices into blocks of size \(B\). For \(r\ge4\) we also add a sparse
family of edges between blocks.

For the converse, we must deduce that \(B\mid n-s\) from an upper
bound on the number of edges in an \(F\)-saturated \(r\)-graph \(G\).
By counting incidences at \((r-1)\)-sets, we show that almost all
of them have the same neighbourhood \(P\) of size \(s\).
For a missing edge, a \emph{witness} is a copy of \(F\) that uses
the edge after we add it. Such witnesses give us a set of size \(B\),
called a \emph{support}, at almost every vertex outside \(P\).
A colouring argument bounds the number of these supports containing
any given vertex.

Even one uncovered vertex could prevent divisibility. Fix an arbitrary
vertex outside \(P\). The overlap bound lets us choose \(k\) other
vertices whose supports are far apart. Adding the missing edge on
these \(r\) vertices forces a support at the prescribed vertex. A
double count then shows that the distinct supports partition
\(V(G)\sm P\), as required.

For triples, two further difficulties arise. The prescribed vertex
may fail to form an edge with some pairs in \(P\). We choose a
labelling of \(P\) that accommodates these exceptions. Also, the
argument for \(r\ge4\) sometimes removes one vertex from a reservoir.
For triples the reservoirs are empty, but a codegree bound shows
that the required clique and its edges to the centre remain intact.

\section{Counting faces}\label{count}

Put \(q=r-2,\ \ell=r-3\). A \emph{face} is a \(k\)-set. Write \(N_G(A)\)
for the set of vertices extending a face \(A\) to an edge, and
\(d_G(A)=|N_G(A)|\). A common extension of an \(r\)-set \(e\) is a vertex
outside \(e\) that belongs to every \(N_G(e-u)\), \(u\in e\). Let
\(c_G(e)\) denote their number. The graph bound of Cameron and
Puleo~\cite{cp} motivates our use of common extensions.

\begin{lemma}\label{lem:count}
Let \(1\le p\le k\) and \(D\ge 5k(rs+1)/(4p)\) be integers. Suppose
\begin{equation*}\tag{C1}\label{C1}
 c_F(e)<s\quad\Longrightarrow\quad
 |\{u\in e:d_F(e-u)>D\}|\ge p\qquad(e\in E(F)).
\end{equation*}
For any \(F\)-saturated \(G\) on \(n\) vertices, let \(t\) be the number
of faces of codegree different from \(s\). Then
\begin{equation}\label{charge}
 r e(G)\ge rs\binom nk+t-O(n^{k-1}).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that \(n\) is large and \(e(G)\le(s+1)n^k\), since
otherwise the bound is immediate. Call a face \emph{small} if its
codegree is less than \(D\), and \emph{large} if its codegree exceeds
\(n/(20kD)\). Summing codegrees shows that only \(O(n^{k-1})\) faces
are large. Let \(\mathcal S\) be the set of small faces and put
\(m=\binom nk-|\mathcal S|\).

Call a small face \(A\) \emph{good} if there are at least \(n/5\)
vertices \(z\notin A\) for which \(A+z\) contains fewer than \(p\)
faces outside \(\mathcal S\). We claim that the number \(u\) of
faces that are not good satisfies
\begin{equation}\label{goods}
 u\le\frac{5k}{4p}m+O(n^{k-1}).
\end{equation}
For a \((k-1)\)-set \(L\), write \(d_L=|\{w:L+w\in\mathcal S,\ w\notin L\}|\).
If \(A\in\mathcal S\) is not good, then for at least \(4n/5-k\)
choices of \(z\notin A\), at least \(p\) of the \(k\) faces
\((A-x)+z\) lie outside \(\mathcal S\). Hence
\[
 \sum_{L\in\binom A{k-1}}d_L\le kn-p(4n/5-k).
\]
All these \(d_L\) are positive. By Cauchy--Schwarz,
\[
 \sum_{L\in\binom A{k-1}}\left(\frac n{d_L}-1\right)
 \ge \frac{k^2}{k-4p/5+pk/n}-k
 =\frac{4kp}{5k-4p}+O(1/n).
\]
There are \(u-m\) small faces that are not good. Summing the
nonnegative terms on the left over all small faces counts each
\(L\) with \(d_L>0\) exactly \(d_L\) times. Thus
\[
 (u-m)\frac{4kp}{5k-4p}
 \le \sum_{L:d_L>0}(n-d_L)+O(n^{k-1})
 \le km+O(n^{k-1}),
\]
since \(\sum_Ld_L=k|\mathcal S|\). This proves \eqref{goods}.

Fix a good face \(A\). From the eligible choices of \(z\), discard
all vertices in \(N_G(A)\) and in the sets \(N_G((A-x)+w)\) for
which \(x\in A\), \(w\in N_G(A)\) and \((A-x)+w\) is not large.
This removes at most \(D+kD\cdot n/(20kD)<n/5\) vertices.
Choose a remaining \(z\). Then \(A+z\) is missing, and fewer than
\(p\) of its faces lie outside \(\mathcal S\). Adding \(A+z\)
increases the codegree of each of its faces by one, so the preimage
of each small face in a witness has codegree at most \(D\) in \(F\).
By \eqref{C1}, \(A+z\) has \(s\) distinct common extensions \(w\)
in \(G\). For each such \(w\), every face of \(A+w\) other than \(A\)
is large, since \(z\in N_G((A-x)+w)\) for every \(x\in A\).

For each good \(A\), count all incidences at \(A\) and the other
\(r-1\) incidences of each of the \(s\) selected edges \(A+w\).
Each selected edge has exactly one small face, so the extra
incidences are distinct and all occur at large faces. The contribution
of \(A\) is \(d_G(A)+(r-1)s\ge rs\), with strict inequality if
\(d_G(A)\ne s\). At least \(t-u\) good faces give a strict inequality.
Faces that are neither small nor large contribute at least
\(Dm-O(n^{k-1})\) further incidences. By \eqref{goods},
\[
\begin{aligned}
 re(G)&\ge rs\left(\binom nk-u\right)+t-u+Dm-O(n^{k-1})\\
 &\ge rs\binom nk+t+\left[D-\frac{5k(rs+1)}{4p}\right]m-O(n^{k-1}).
\end{aligned}
\]
The coefficient of \(m\) is nonnegative by the choice of \(D\).
\end{proof}

We apply \eqref{C1} with \(p=q=r-2\). For \(r=3\) take \(D=8s\),
since \(5(3s+1)/2\le8s\). For \(r\ge4\) take \(D=2rs\), since
\(k/q\le3/2\) and \(15(rs+1)/8\le2rs\).

\section{The forbidden hypergraph}\label{construction}

The upper bound in Section~\ref{upper} explains the choice of two
special edges in \(F\). Outside the \(s\) universal vertices, an
\(r\)-set meeting \(r\) blocks takes one vertex from each. An \(r\)-set
meeting \(r-1\) blocks takes two vertices from one block and one from
each of the others. There are \(\Theta(n^{r-1})\) sets of the second
type alone. We arrange that adding any set of either type creates a
copy of \(F\). A maximal \(F\)-free extension can then add only
\(O(n^{r-2})\) edges.

The core \(Q\) of \(F\) has size \(r+s\). It contains a \(q\)-set \(H\)
with a distinguished point \(a'\), and disjoint pairs
\(\{b_i,c_i\}\) outside \(H\), called rows. Put
\[
 H^-=H-a',\qquad A_i=H\cup\{b_i,c_i\},\qquad T_i=Q\sm A_i .
\]
For \(i\in\{0,1\}\), we map \(T_i\) onto the \(s\) universal vertices.
Each centre in \(A_i\), together with its private vertices, fills one
block of size \(B\). The two choices of \(i\) correspond to the two
types of missing edge (Figure~\ref{fig:placements}). For the first
type we use \(E_0\), which consists of all \(r\) centres in \(A_0\).
For the second we use \(E_1\), obtained from \(A_1\) by replacing
\(a'\) with a second vertex \(v\) from the block of \(b_1\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  block/.style={rounded corners=3pt,draw=black!58,line width=.5pt},
  band/.style={rounded corners=4pt,fill=navy!11,draw=navy!65,line width=.5pt},
  point/.style={circle,draw=navy,fill=navy,inner sep=0pt,minimum size=4.7pt}]
  \draw[black!22] (0,-.17) -- (0,1.91);
  \begin{scope}[xshift=-36mm]
    \node at (0,1.68) {\(E_0=A_0\)\quad\textit{four blocks}};
    \foreach \x in {-2.37,-.79,.79,2.37}
      \draw[block] (\x-.64,0) rectangle (\x+.64,1.25);
    \draw[band] (-2.72,.18) rectangle (2.72,.55);
    \foreach \x/\labtext in {-2.37/{a'},-.79/{a},.79/{c_0},2.37/{b_0}} {
      \node[point] at (\x,.365) {};
      \node at (\x,.90) {\(\labtext\)};
    }
  \end{scope}
  \begin{scope}[xshift=36mm]
    \node at (0,1.68) {\(E_1=(A_1-a')+v\)\quad\textit{three blocks}};
    \foreach \x in {-2.46,-1.06,.34}
      \draw[block] (\x-.55,0) rectangle (\x+.55,1.25);
    \draw[block] (1.19,0) rectangle (3.01,1.25);
    \draw[band] (-1.41,.18) rectangle (2.78,.55);
    \node[point,fill=white] at (-2.46,.365) {};
    \node at (-2.46,.90) {\(a'\)};
    \foreach \x/\labtext in {-1.06/{a},.34/{c_1},1.75/{b_1},2.45/{v}} {
      \node[point] at (\x,.365) {};
      \node at (\x,.90) {\(\labtext\)};
    }
  \end{scope}
\end{tikzpicture}
\caption{The two placements for \(r=4\) and \(H=\{a',a\}\).
Each box represents a block of size \(B\). The solid dots form the
added edge. On the right, \(a'\) occupies a block disjoint from that edge.}
\label{fig:placements}
\end{figure}

The remaining rows serve the converse. Each carries an attachment
whose presence at a suitable support would allow us to complete a
copy of \(F\). We use attachments \lab{2}--\lab{5} for \(r\ge4\)
and \lab{6}, \lab{7} for triples to bound the number of initial
supports containing any given vertex (Lemma~\ref{colour}).
For all \(r\), excluding \lab{6} and \lab{7} restricts how a clique
can meet a support and yields the sharp incidence bound~\eqref{inc}.
Excluding \lab{8} and \lab{9} then helps identify the preimage of
a missing edge through a prescribed vertex (Lemma~\ref{force}).
For triples we exclude \lab{9} where needed without including it in \(F\).

\subsection{Core and parameters}

In both cases \(B=2d+1\). The remaining parameters are
\begin{equation}\label{params}
\begin{array}{c|ccccc}
 &h&g&d&T&N\\ \hline
 r=3&s+4&s+3&4s+9&0&0\\
 r\ge4&rs&3h&6g&2B&6(r+s)T
\end{array}
\end{equation}
Consider a putative embedding of \(F\) in the construction of
Section~\ref{upper}. Delete from \(F\) the vertices mapped to the
\(s\) universal vertices. At least \(r\) centres remain. We define
a symmetric compatibility relation on distinct core vertices so that
the only pairwise compatible sets of size at least \(r\) are the
\(A_i\). The edges defined below will force the surviving parts of
the supports of any two remaining incompatible centres into the same
block. This is impossible, since together they contain at least
\(2B-s>B\) vertices.

\topic{The core for \(r\ge4\)}
Take rows \(0,\ldots,9\) and partition the remaining core vertices
into \(R=R_6\sqcup R_7\), where \(|R_6|=18,\ |R_7|=s-36\ge18\).
Within the union of \(H\) and the rows, two vertices are incompatible
exactly when they belong to different rows. Each vertex of \(R_i\)
is compatible only with \(b_i\). This proves the assertion about
pairwise compatible sets. Moreover, at most \(q\) vertices are
compatible with both members of an incompatible pair. For vertices
in different rows these common partners are precisely the vertices
of \(H\), and a vertex in \(R\) has only one partner.

\topic{The core for triples}
Take rows indexed by \(D_0=\{0,1,6,7,8\}\) and column labels
\(a_j\) indexed by the same set. Use the following grid of vertices
\(w_{ij}\), with four positions left empty.
\[
\begin{array}{c|ccccc}
 &a_0&a_1&a_6&a_7&a_8\\\hline
 b_0 &w_{00}&w_{01}&w_{06}&w_{07}&w_{08}\\
 b_1 &w_{10}&-&w_{16}&w_{17}&-\\
 b_6 &w_{60}&w_{61}&w_{66}&w_{67}&w_{68}\\
 b_7 &w_{70}&w_{71}&w_{76}&w_{77}&w_{78}\\
 b_8 &w_{80}&-&w_{86}&w_{87}&-
\end{array}
\]
Set \(H=\{a'\}=\{a_0\}\) and \(c_i=w_{i0}\). The five row labels
\(b_i\), five column labels and 21 grid vertices account for 31
vertices. Add \(s-28\) further vertices to complete the core.
Declare every pair in each \(A_i\) compatible. For each occupied
position with \(i\ne1\) and \(j\ne0\), also declare \(b_i\)
compatible with \(a_j\) and \(w_{ij}\). There are no other compatible
pairs. Each grid vertex outside column zero has at most one partner.
No two row labels and no two column labels are compatible. Hence
the only pairwise compatible sets of size at least three are the \(A_i\).

For each occupied position other than \((0,0)\), call
\(b_i a_j w_{ij}\) a \emph{hole}. Two holes share at most one vertex.
Every hole outside column zero contains an incompatible pair.
An incompatible pair in a hole has no common compatible partner
outside that hole. Indeed, for \(j\ne0\) the only possible partner
of \(w_{ij}\) is \(b_i\), and \(b_1,a_j\) have no common partner.

\subsection{Supports}

For \(r\ge4\), we force a triple outside the universal set into one
block by extending it to an edge with every \(\ell\)-subset of a large
disjoint set, called a reservoir (Lemma~\ref{locate}). For disjoint
\(\{t\},U,W\), write
\[
 \LL(t;U;W)=\{tuvZ:\{u,v\}\in\textstyle\binom U2,\
                              Z\in\textstyle\binom W\ell\}.
\]
For triples every reservoir is empty. Since \(\binom{\varnothing}{0}
=\{\varnothing\}\), the edges of \(\LL(t;U;\varnothing)\) are precisely
the triples consisting of \(t\) and two vertices of \(U\).

For each \(t\in Q\) take a set \(C_t\) of \(2d\) private vertices.
The \emph{support} \(\MM_t=\{t\}\cup C_t\) has centre \(t\) and
order \(B\). Partition \(C_t\) into cells and make each cell a clique.
Give each centre a primary reservoir \(\Lambda_t\). For triples it is
empty and there are always two cells of order \(d\).
For \(r\ge4\) use the following table, with \(\II=\{0,2,3,4,5\}\).
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Centre & Cells & Size of each cell & \(|\Lambda_t|\)\\
\midrule
\(b_i,\ i\in\II\) & 2 & \(d\) & \(N\)\\
\(b_i,\ 6\le i\le9\) & 4 & \(d/2\) & \(2T\)\\
All others & 2 & \(d\) & \(4T\)\\
\bottomrule
\end{tabular}
\end{center}
All new sets and vertices in the construction are disjoint unless
a choice from a previously specified set is required.

At each centre \(t\) include all \emph{primary edges}
\(\LL(t;C_t;\Lambda_t)\), allowing pairs from the same cell or
from different cells. For each core vertex \(z\) incompatible with
\(t\), include the \emph{arrow} from \(t\) to \(z\), consisting of the edges
\[
 tzuZ,\qquad u\in C_t,\quad Z\in\textstyle\binom{\Lambda_t}\ell .
\]
The reverse arrow uses \(C_z,\Lambda_z\).
For \(r\ge4\) and \(t=b_i,\ i\in\II\), give each cell \(K\) its own
secondary reservoir \(\Omega_K\) of size \(4T\). Include
\(\LL(t;K;\Omega_K)\) and the \emph{marked edges}
\(\LL(\rho;K;\Lambda_t)\) for each \(\rho\in R\).

Choose \(v\) in the first cell at \(b_1\). Include the two edges
\[
 E_0=A_0,\qquad E_1=H^-\cup\{b_1,c_1,v\}.
\]
For \(r\ge4\) choose disjoint \(g\)-sets \(U_1,V_1\) in that cell
with \(v\in U_1\), and include
\begin{equation}\label{enlarge}
 b_1uwZ,\qquad u\in U_1,\quad w\in V_1,\quad
 Z\in\textstyle\binom{\Lambda_{b_1}\cup H^-}\ell .
\end{equation}
Still assuming \(r\ge4\), take a set \(J\) of \(D+r\) new vertices
and include every \(r\)-set in \(Q\cup J\cup\{v\}\) that contains
an incompatible pair.

For \(r=3\), include all triples in \(Q\) except the holes. Also
include \(c_1vz\) for every \(z\in T_1\). Each such triple contains
the incompatible pair \(c_1z\). In both cases \(E_0\) is an edge
and \(A_i\) is missing for every \(i\ne0\).

\subsection{Attachments}\label{att}

For \(r\ge4\) use all eight attachments below. For triples use only
\lab{6}, \lab{7} and \lab{8}, with \(W=\varnothing\).
Attachment \lab{\(i\)} is placed at \(b_i\). The symbols \(z,\xi\)
denote new vertices, and the sets \(U,W\) are local to each item.

\begin{enumerate}[label=\textbf{(\arabic*)},start=2,leftmargin=2.3em,itemsep=3pt]
\item Choose \(w\) in the first cell. Take a new clique \(U\) of order
\(3g\) and a new \(2T\)-set \(W\). Include \(\LL(z;U+w;W)\).
\item Proceed as in \lab{2}, but choose \(W\) from the secondary reservoir
of the first cell.
\item Choose a \(3g\)-set \(U\) in the first cell. Take a new \(2T\)-set
\(W\) and include \(\LL(z;U;W)\).
\item Proceed as in \lab{4}, but choose \(W\) from the secondary reservoir
of the first cell.
\item Form a clique on one vertex of the first cell and \(h-1\) new vertices.
\item Choose a \(g\)-set \(U\) in the first cell. Take a new \(T\)-set
\(W\) and include \(\LL(z;U;W)\).
\item Choose a \(g\)-set \(U\) in the first cell. Take a new \(T\)-set
\(W\) and include \(\LL(b_8;U+\xi;W)\).
\item Take a new clique \(U\) of order \(g\) and a new \(T\)-set \(W\).
Include \(\LL(b_9;U;W)\).
\end{enumerate}

For triples, each of \lab{6} and \lab{7} gives an \(h\)-clique.
The former adds \(h-1\) vertices and the latter adds one.
Including \(\xi\) from \lab{8}, we obtain \(f=(s+3)B+h+1\).
For \(r\ge4\) the supports contribute \((r+s)B\) vertices.
The primary reservoirs contribute
\(5N+8T+4(r+s-9)T\), the secondary reservoirs \(40T\), and
the attachments \(7g+h+5+7T\). Adding \(J\) gives
\[
 f=(r+s)B+D+r+5N+\big(4(r+s)+19\big)T+7g+h+5,
\]
as stated in Theorem~\ref{main}.

\subsection{Placing attachments at centres in a prescribed set}\label{sources}

Fix an \(s\)-set \(P\) in a host \(r\)-graph. Call vertices outside
\(P\) \emph{external}. A \emph{source} at \(y\) consists of an external
support with centre \(y\) and two \(d\)-vertex clique cells, an external
primary reservoir \(\Lambda_y\) of size \(N\) disjoint from the support,
the edges \(\LL(y;C_y;\Lambda_y)\) and arrows from \(y\) to every
vertex of \(P\). For \(r\ge4\) it also has marked edges for a specified
set \(P_y^{\rm mark}\subseteq P\).

Suppose \(b_i\) maps into \(P\). We describe how to embed its cell
cliques and all attachment edges disjoint from \(P\). Ordinarily,
we place each cell inside a cell of a separate source. For the first
cell at a centre with an attachment, we use the following rules.
\begin{itemize}
\item In \lab{2}--\lab{5}, place the first cell \(K\) in one cell
at \(y\) and set \(z=y\). In \lab{2} and \lab{3}, place the new
clique in the other cell, so that the pairs involving \(w\) use both
cells at \(y\). Take \(W\subseteq\Lambda_y\). In \lab{3} and \lab{5},
place all of \(\Omega_K\) in \(\Lambda_y\) and take \(W\) within it.
If \(b_i\) maps into \(P_y^{\rm mark}\), the marked edges then supply
all of \(\LL(b_i;K;\Omega_K)\).
\item In \lab{6} for \(r\ge4\) put the cell and the new vertices in one
cell at \(y\), since \(d/2+h-1\le d\). For triples put the specified
private vertex at \(y\), the other \(d-1\) cell vertices in one cell
and the \(h-1\) new vertices in the other. Each source cell together
with \(y\) is then a clique.
\item In \lab{7} put the cell in one cell at \(y\), set \(z=y\) and
take \(W\subseteq\Lambda_y\).
\item In \lab{8}, \lab{9} use the ordinary cell placements. Put the
new clique in \lab{9} in one additional source cell. Leave \(\xi,W\)
in \lab{8} and \(W\) in \lab{9} free.
\end{itemize}
We use these placements in Section~\ref{upper} and Lemma~\ref{fill}.
In each application we ensure injectivity and check the remaining edges.

\section{The upper bound}\label{upper}

Let \(n=s+mB\), where \(m\) is sufficiently large. We construct an
\(r\)-graph \(G_0\) as follows. Fix an \(s\)-set \(P\) and partition
the remaining vertices into \(m\) blocks of size \(B\). Include all
\(r\)-sets that meet \(P\) or lie in a single block. For triples this
completes the construction.

For \(r\ge4\) we also include some edges between blocks. Colour each
block with two colours in classes of sizes \(d,d+1\). For each block
\(K\), distribute the other blocks as evenly as possible among the
vertices of \(K\). Write \(\pi_K(L)\in K\) for the vertex to which
\(L\ne K\) is assigned. The assignments for different \(K\) can be
made independently.

Take three vertices in \(K\) and one vertex from each of \(\ell\)
distinct other blocks. Include the resulting edge if the three vertices
in \(K\) are not all of the same colour, or if one of them, say \(t\),
satisfies \(\pi_K(L)=t\) for every other block \(L\) used.
In both cases the edge count is
\[
 e(G_0)=\binom nr-\binom{n-s}r+O(m^{1+\ell})
       =s\binom nk+O(n^{k-1}).
\]

\begin{lemma}\label{locate}
In \(G_0-P\), every clique of order at least \(h\) lies in one block.
An external triple also lies in one block if it forms an edge with every
\(\ell\)-subset of a disjoint external set of size at least \(T-s\).
\end{lemma}

\begin{proof}
For \(r=3\) both assertions follow because every external edge lies
in a single block. Suppose \(r\ge4\). Each external edge has a unique
block containing at least two of its vertices. In fact, this block
contains at least three, so replacing one vertex of the edge to obtain
another edge preserves the block. Any two \(r\)-subsets of a clique
are connected by a sequence of such replacements. The same holds for
the extensions of the given triple. In either case write \(K\) for
the common block.

For the triple, at least \(T-s-B\ge\ell\) vertices of the extension
set lie outside \(K\). Extending the triple by \(\ell\) of them forces
all three of its vertices into \(K\).

For the clique, at most \(r-3\) vertices lie outside \(K\). Suppose
one of them lies in a block \(L\ne K\). For \(r\ge5\) it cannot form
an edge with \(r-1\) vertices of \(K\). For \(r=4\), since \(h\ge216\),
we can choose three clique vertices in \(K\) of the same colour,
all distinct from \(\pi_K(L)\). These three cannot form an edge with
the vertex in \(L\) either.
\end{proof}

\topic{Why \(G_0\) is \(F\)-free}
Suppose \(F\) embeds in \(G_0\). Delete from \(F\) the at most \(s\)
vertices mapped into \(P\). Apply Lemma~\ref{locate} to each surviving
centre and any two of its surviving private vertices, using the
remaining primary reservoir. Thus each surviving centre lies in one
block with all its surviving private vertices. An arrow between two
surviving centres would put both supports in the same block, which
cannot hold their \(2B-s\) or more remaining vertices. The surviving
core is therefore pairwise compatible. Since it has size at least
\(r\), it is exactly one \(A_i\). All deletions were in the core,
so each surviving support fills a different block.

For \(i=0,1\), the edge \(E_i\) meets \(r-i\) blocks, more than the
\(r-2\) allowed for an external edge. In every other case the
attachment at \(b_i\) forces an additional vertex into a full block.
For \(i=2,3\), apply Lemma~\ref{locate} to \(zwu\) with \(u\in U\).
For \(i=4,5,7\), use \(z\) and two vertices of \(U\). For \(i=6\),
apply the clique assertion of the lemma. For \(i=8,9\), use
\(b_8u\xi\) and \(b_9uu'\), respectively, with \(u,u'\in U\)
distinct. This rules out every row.

\topic{Adding a missing edge}
If an external \(r\)-set meets \(r\) blocks, map \(E_0\) onto it
and \(T_0\) onto \(P\). If it meets \(r-1\) blocks, map \(E_1\)
onto it with \(b_1,v\) in the block containing two vertices. Place
\(a'\) in a fresh block and map \(T_1\) onto \(P\).
In either case the support of each external centre fills its block.
For triples in the second case, we may map \(b_1\) and \(v\) to the
two prescribed vertices in the same block in either order.

For \(r\ge4\) the second placement requires some care. Choose the
images of \(V_1\) in the colour class opposite to \(b_1\), avoiding
\(v\). At least \(d-1\) vertices are available. Now place \(U_1\)
with \(v\) in its prescribed position and complete the cells.
Every triple \(b_1uw\) in \eqref{enlarge} uses both colours.

For \(r\ge4\), let \(t\) be an external centre in a block \(K\).
Place each vertex of its primary and secondary reservoirs in a
separate fresh block \(L\) with \(\pi_K(L)=t\). This supplies the
ordinary reservoir edges. In \eqref{enlarge}, the vertices of \(H^-\)
also occupy distinct blocks outside \(K\).

Each unused block can supply a source, with all marks when needed.
For each centre mapped into \(P\), use the placements of
Section~\ref{sources}, including the ordinary cell placements at
centres without attachments. Use fresh blocks throughout and fill
the free positions injectively. We need only a bounded number of
blocks. For \(r\ge4\) the number assigned to each vertex tends to
infinity with \(m\).

Every edge meeting \(P\) is already present. Outside \(P\), the only
edge left to supply is \(E_i\). Indeed, \(A_i\) is pairwise compatible,
\(R\subseteq T_i\) when there are marks, and for triples each edge
\(c_1vz\) with \(z\in T_1\) meets \(P\). Thus adding the given
\(r\)-set creates a copy of \(F\).

Extend \(G_0\) to a maximal \(F\)-free hypergraph on the same vertices.
Every edge added in this process meets at most \(r-2\) blocks. There
are only \(O(n^{r-2})\) such external sets, which proves the upper
bound in \eqref{eq:upper}.

\section{Local structure of a sparse saturated hypergraph}\label{low}

\begin{lemma}\label{check}
The constructed \(F\) satisfies \eqref{C1}. Its only edge all of whose
faces have codegree at most \(s+1\) is \(E_0\), and
\(N_F(E_0-u)\sm E_0=T_0\) for every \(u\in E_0\).
If \(e=xyU\in E(F)\) with \(|U|=q\) and \(d_F(e-x),d_F(e-y)\le s+1\),
write \(L=(N_F(e-x)\cup N_F(e-y))\sm e\). Then
\begin{equation*}\tag{C2}\label{C2}
 |L|>s\quad\text{or}\quad
 \bigl(|L|=s\ \text{and}\ L\subseteq N_F(e-u)\ \text{for every }u\in U\bigr).
\end{equation*}
\end{lemma}

\begin{proof}
Call a face \emph{high} if its codegree exceeds \(D\). Every clique
specified in the construction has order at least \(h\). Thus each
edge in such a clique has at least \(h-r>s\) common extensions, and
each of its faces has codegree greater than \(s+1\).

\topic{Triples}
An incompatible pair has codegree at least \(2d>D\) by its arrow.
A centre and one of its private vertices form a high pair, of
codegree at least \(2d-1\). Each arrow edge and each primary edge
therefore has at least two high pairs. The edges in \lab{7} belong
to an \(h\)-clique. Each extra edge \(b_8u\xi\) in \lab{8} has the
high pair \(b_8u\), and \(d_F(b_8\xi)\ge g>s+1\).

No hole contains a pair of \(E_0\), and no other family adds a
neighbour outside \(Q\) to any such pair. Every vertex of \(T_1\)
extends all three pairs of \(E_1\). For \(b_1c_1\) this follows from
the core triples, for \(c_1v\) from the extra triples, and for \(b_1v\)
from the arrows out of \(b_1\). Moreover, \(b_1v\) is high. Thus
both \(E_0\) and \(E_1\) satisfy \eqref{C1} and \eqref{C2}.

Every other core edge \(e\) contains an incompatible pair. If two
pairs have codegree at most \(s+1\), both are compatible, so the
third pair \(xy\) is incompatible. Every vertex of \(Q\sm e\)
extends at least one of the two low pairs. Otherwise two holes would
share both that vertex and the common vertex of the low pairs.
Moreover, \(xy\) lies in no hole. If it did, the third vertex of
\(e\), being compatible with both \(x\) and \(y\), would have to be
the third vertex of that hole. This proves \eqref{C2}.

Finally, in \(c_1vz\) with \(z\in T_1\), the pair \(c_1z\) is high.
All \(s\) vertices of \((T_1-z)+b_1\) extend \(c_1v\). They also
extend \(c_1z\), since the only hole through \(c_1\) is \(A_1\).

\topic{Higher uniformities}
In any family \(\LL(t;U;W)\), fixing all but one of the positions
leaves at least \(\min\{g-1,T-\ell+1\}>D\) choices whenever the
free position is not the first. The same holds in \eqref{enlarge}.
In an arrow \(tzuZ\), we can replace \(z\) by any private vertex
at \(t\) other than \(u\), obtaining a primary edge. The private
and reservoir positions vary freely within their respective sets.
Thus in each of these families only deletion of the first vertex
can yield a face that is not high.

For \(i=0,1\), every face of \(E_i\) retains at least one row
vertex, so every vertex of \(T_i\) extends it. For \(E_0\) these
are the only extensions outside \(E_0\). Indeed, \(E_1\) contains
no face of \(E_0\), and every family outside the core construction
uses at most \(r-2\) core vertices per edge. The face \(E_1-c_1\)
is high by \eqref{enlarge}. Both edges satisfy \eqref{C2} because
each has the \(s\) common extensions in \(T_i\).

Finally, let \(e\) be an edge in \(Q\cup J\cup\{v\}\) containing an
incompatible pair. All \(q\) faces retaining that pair are high,
since they extend into \(J\). If \(e-x,e-y\) both have codegree at
most \(s+1\), then \(xy\) is the only incompatible pair in \(e\).
As \(x,y\) have at most \(q\) common compatible partners, at least
\(|Q|-2-q=s\) other core vertices are incompatible with \(x\) or
\(y\). All lie outside \(e\) and belong to \(L\). If \(|L|=s\),
they exhaust \(L\), and each can replace any \(u\in U\) because
\(xy\) remains. This proves the lemma.
\end{proof}

Lemmas~\ref{lem:count} and~\ref{check} give the matching lower
bound in \eqref{eq:upper}. To prove \eqref{eq:gap}, set
\[
 \varepsilon=2^{-10rf},\qquad \delta=\varepsilon^{100}.
\]
For the rest of the proof, let \(G\) be an \(F\)-saturated \(r\)-graph
on \(n\) vertices with \(e(G)\le(s/k!+\delta)n^k\).
Our goal is to show that \(B\mid n-s\) for all sufficiently large
\(n\). All constants may depend on \(r,s\). We take \(n\) large enough
that every \(O(1/n)\) error below is smaller than \(\varepsilon^{110}\).
We use \(r!\le f^r\le 2^{rf}\).

\subsection{A common neighbourhood}

By \eqref{charge}, the proportion of faces with codegree different
from \(s\) is at most \(r!\delta+O(1/n)\le\varepsilon^{96}\).
A uniformly chosen \(r\)-set is an edge with probability \(O(1/n)\).
If it is missing and all its faces have codegree \(s\), then all
faces of its preimage in a witness have codegree at most \(s+1\).
By Lemma~\ref{check}, this preimage is \(E_0\). The image of \(T_0\)
is therefore the entire neighbourhood of each face in \(G\).

Choose two faces independently and uniformly. They are disjoint
except with probability \(O(1/n)\). Order each at random and replace
the vertices of the first by those of the second, one at a time.
Conditional on disjointness, the union of two consecutive faces is
a uniform \(r\)-set at each step. A union bound over the \(k\) steps
shows that the two original faces have the same neighbourhood of
size \(s\) except with probability at most
\(kr\varepsilon^{96}+O(1/n)\le\varepsilon^{94}\).
By averaging we can fix the first face so that its neighbourhood
\(P\) has size \(s\) and satisfies
\begin{equation}\label{common}
 \Pr_{A\in\binom{V(G)}k}\big(N_G(A)\ne P\big)\le\varepsilon^{94}.
\end{equation}

Call an \(r\)-set \emph{standard} if every face has neighbourhood
\(P\). Every standard set is external and missing. By \eqref{common},
the proportion of nonstandard sets is at most \(\varepsilon^{93}\).
For any missing edge, call a witness \emph{aligned} if it maps
\(E_0\) onto the missing edge and \(T_0\) onto \(P\). Every witness
for a standard set is aligned. For \(r\ge4\) it follows that \(P\)
is a clique, since every \(r\)-set in \(T_0\) contains an incompatible
pair. For triples we keep track of the labelling of \(P\) given by
the witness.

\subsection{Mixed edges}

Call an external \(j\)-set \(D'\), \(1\le j\le k\), \emph{complete to
\(P\)} if it forms an edge with every \((r-j)\)-subset of \(P\).

\begin{lemma}\label{mix}
Let \(L\) be empty or a single external vertex, and let \(Z\) consist
of at least \(n/2\) external vertices disjoint from \(L\).
Suppose all but an \(\varepsilon^{90}\)-fraction of the
\((r-|L|)\)-sets \(Y\) in \(Z\) give a missing \(L\cup Y\) with an
aligned witness. For \(1\le j\le k\) with \(j\ge |L|\), all but an
\(\varepsilon^{44}\)-fraction of the \((j-|L|)\)-sets \(A\) in \(Z\)
give \(L\cup A\) complete to \(P\).
For \(r=3\) omit only the conclusion for \(|L|=j=1\).
\end{lemma}

\begin{proof}
Every face of a missing edge with an aligned witness is complete
to \(P\). Choosing a uniform face containing \(L\) proves the case
\(j=k\).

For triples it remains to consider \(L=\varnothing,\ j=1\).
For each \(R\in\binom P2\) put \(D_R=\{z\in Z:R+z\notin E(G)\}\).
A triple with an aligned witness contains at most one vertex of
\(D_R\). Otherwise two holes in that witness would share the preimage
of \(R\). Sampling the first two vertices of a uniformly ordered
random triple gives
\(\binom{|D_R|}2/\binom{|Z|}2\le\varepsilon^{90}\).
Taking the union over \(R\), we obtain a failure fraction of at most
\(\binom s2(\varepsilon^{45}+1/|Z|)\le\varepsilon^{44}\).

Suppose \(r\ge4\). In an aligned witness every nonempty proper subset
of the added edge is complete to \(P\), with the possible exception
of the image of \(H\). Indeed, the only pairwise compatible \(r\)-sets
meeting both \(A_0\) and \(T_0\) are the \(A_i\) with \(i\ne0\),
and each meets \(A_0\) precisely in \(H\). For \(j\ne q\), it suffices
to choose a uniform \((j-|L|)\)-subset of a uniform \(Y\).

For \(j=q\), let \(\beta\) be the failure fraction. Choose a uniform
\((q-|L|-1)\)-set in \(Z\), possibly empty, and extend it twice by
independent uniform vertices of \(Z\) outside the chosen set.
The probability that both extensions fail after adjoining \(L\) is
at least \(\beta^2\), since the mean square of the conditional failure
probability is at least the square of its mean. The extensions are
distinct except with probability \(O(1/n)\). When distinct, their
union together with one uniform unused vertex of \(Z\) gives a uniform
\(Y\). Two distinct failures rule out an aligned witness for
\(L\cup Y\), so \(\beta^2\le\varepsilon^{90}+O(1/n)\).
\end{proof}

Apply Lemma~\ref{mix} with \(L=\varnothing\) and \(Z=V(G)\sm P\),
using the standard sets. Let \(X\) consist of the external vertices
\(x\) that pass the following tests. Among faces containing \(x\),
at most an \(\varepsilon^{20}\)-fraction have neighbourhood different
from \(P\). Also, for each size \(1,\ldots,k\), at most an
\(\varepsilon^{20}\)-fraction of the external sets of that size
containing \(x\) fail to be complete to \(P\). By averaging,
\[
 |V(G)\sm X|\le\varepsilon^{23}n .
\]
For distinct \(x,y\in X\), a uniform \(q\)-set \(U\) outside
\(P\cup\{x,y\}\) satisfies \(N_G(xU)=N_G(yU)=P\) except with probability
at most \(2\varepsilon^{20}+O(1/n)\). Whenever both equalities hold,
\(xyU\) is missing. In a witness, the two corresponding faces have
codegree at most \(s+1\). The union of their neighbourhoods outside
the preimage of the added edge maps into \(P\). By \eqref{C2} this
union must map onto \(P\), and every vertex of \(P\) can replace
any member of \(U\). Deleting a uniformly chosen member of \(U\)
therefore gives
\begin{equation}\label{pairs}
 \Pr_Z\big(\rho xyZ\in E(G)\ \text{for all }\rho\in P\big)
 \ge1-\varepsilon^{19}
\end{equation}
for a uniform external \(\ell\)-set \(Z\) avoiding \(x,y\).
In particular, for triples every pair in \(X\) is complete to \(P\),
since \(Z=\varnothing\) is the only choice. Every singleton in \(X\)
is also complete to \(P\) by definition.

Call an \(r\)-set \emph{regular} if it is standard, lies in \(X\) and
all its nonempty proper subsets are complete to \(P\). The fraction
that are not regular is at most
\(\varepsilon^{93}+r\varepsilon^{23}+2^r\varepsilon^{44}+O(1/n)
\le\varepsilon^{22}\).

\section{Sources from the initial witnesses}\label{overlap}

Choose one witness for each regular set and let \(I_0\) be the set
of all images of \(b_0\) in these witnesses. Since every regular
\(r\)-set meets \(I_0\),
\[
 |V(G)\sm I_0|/n\le\varepsilon^{22/r}+O(1/n)\le 2^{-210f}.
\]
For each \(y\in I_0\), retain one witness \(F_y\) in which \(b_0\)
maps to \(y\). This is a labelled copy of \(F\) in \(G+e\) for some
regular set \(e\). Write \(\MM_y,C_y,\Lambda_y\) for the images of
the support, private set and primary reservoir at \(b_0\). The cell
cliques, primary edges and arrows at \(b_0\) are already present in
\(G\), since every such edge contains a private vertex. For \(r\ge4\)
we thus have a source at \(y\), with \(P_y^{\rm mark}\) the image
of \(R\), of size \(s-18\).

\begin{lemma}\label{swap}
At the retained support, neither \lab{6} nor \lab{7} for triples,
nor any of \lab{2}--\lab{5} for \(r\ge4\), can occur with all new
vertices outside \(V(F_y)\).
Cells with their reservoirs can be interchanged and vertices within
each cell and each reservoir permuted arbitrarily.
\end{lemma}

\begin{proof}
Suppose attachment \lab{\(i\)} occurs. Interchange rows \(0,i\)
together with their supports and reservoirs, and replace the old
attachment at \(b_i\) by the given one. For triples, move the grid
vertices with their rows. Both rows are full and row 1 stays fixed,
so the interchange preserves compatibility, the family of triples
at occupied positions and the rule at \(v\). For \(r\ge4\) it
preserves all markings and the rule at \(b_1\). In \lab{3} and
\lab{5} the chosen \(W\) already lies in the appropriate secondary
reservoir.

In both cases the new embedding no longer needs the old image of
\(E_0\). Its new image consists of the old image of \(H\) and two
vertices of \(P\). This is an edge of \(G\) by regularity, so the
new embedding gives a copy of \(F\) in \(G\), a contradiction.
\end{proof}

\begin{lemma}\label{colour}
Every vertex occurs in at most \(\Delta=1+4^f\) retained supports.
\end{lemma}

\begin{proof}
Fix a vertex \(w\). For each \(y\) with \(w\in C_y\), let \(K_y\)
be the cell containing \(w\) and \(\Omega_y\) its secondary reservoir,
empty for triples. Prescribe colours \(1,2,3,4\), respectively, on
\[
 \{y\},\quad K_y,\quad\Omega_y,\quad
 V(F_y)\sm(\{y\}\cup K_y\cup\Omega_y).
\]
Colour each vertex of \(G\) independently and uniformly with one of
the four colours. Each prescription holds with probability \(4^{-f}\).
Suppose the prescriptions for two distinct centres \(y,z\) both hold.
The first colour forces \(z\notin V(F_y)\). The second and third
force the vertices of \(K_z,\Omega_z\) that lie in \(V(F_y)\) to
belong to \(K_y,\Omega_y\), respectively.

For triples, \(K_z+z\) is a clique. If at least \(h-1\) vertices of
\(K_z\) avoid \(V(F_y)\), they give \lab{6} together with \(w\).
Otherwise \(|K_z\cap K_y|\ge d-h+2\ge g\). Take \(g\) of these
vertices and use \(z\) for the new vertex in \lab{7}.

For \(r\ge4\), since \(|K_z|=6g\), we can choose a \(3g\)-set
\(U\) in \(K_z\) lying entirely outside \(V(F_y)\) or entirely
inside \(K_y\). Similarly, choose a \(2T\)-set \(W\) in \(\Omega_z\)
lying entirely outside \(V(F_y)\) or entirely inside \(\Omega_y\).
Both the clique \(K_z\) and the family \(\LL(z;K_z;\Omega_z)\)
are present in \(G\). If \(U\) lies outside \(V(F_y)\), use
\(w\in K_z\) to obtain \lab{2} or \lab{3} at \(y\), according to
the location of \(W\). If \(U\) lies inside \(K_y\), we obtain
\lab{4} or \lab{5} in the same way.

In every case we contradict Lemma~\ref{swap}. The events are
therefore pairwise disjoint, so there are at most \(4^f\) centres
\(y\) with \(w\in C_y\). The vertex \(w\) itself is a centre at
most once.
\end{proof}

Let \(I=\{y\in I_0:\MM_y\subseteq X\}\). Each vertex outside \(X\)
rules out at most \(\Delta\) centres by Lemma~\ref{colour}.
Since \(\Delta\le2^{3f}\),
\begin{equation}\label{many}
 n-|I|\le(2^{-210f}+\Delta\varepsilon^{23})n\le 2^{-200f}n.
\end{equation}
Every retained support with centre in \(I\) now supplies a source.
For triples, \eqref{pairs} supplies all arrows to \(P\), since the
whole support lies in \(X\). For \(r\ge4\) the reservoirs may overlap
and their vertices need not lie in \(X\).

\section{Extending a support}\label{complete}

Fix an external vertex \(x\). Consider a support
\(\MM_x=\{x\}\cup C_x\) of \(B\) external vertices, with \(C_x\)
partitioned into two cliques of order \(d\). We require an external
reservoir disjoint from \(\MM_x\) that supplies all primary edges at
\(x\). The reservoir is empty for triples and has size at least
\(4T\) for \(r\ge4\). In the latter case we call the support
\emph{admissible} if it also supplies arrows to a set
\(P_x^{\to}\subseteq P\) of size at least \(s-18\).
We require neither marks nor secondary reservoirs at \(x\).

\subsection{Choosing labels for triples}

For \(r=3\), call a support at \(x\) \emph{ready for row \(j\)} if
some bijection \(T_j\to P\), together with \(b_j\mapsto x\), supplies
all core triples on \(T_j+b_j\) and, using \(C_x\), all arrows from
\(b_j\) to the vertices of \(T_j\) incompatible with \(b_j\).
A support is \emph{admissible} if it is ready for rows 6 and 7.
The two bijections may differ.

\begin{lemma}\label{labels}
For triples, the support of any point of the added edge in any
aligned witness is admissible. For \(y\in I\) the retained support
is also ready for row 8.
\end{lemma}

\begin{proof}
Let \(\alpha\in\{a_0,b_0,c_0\}\) map to \(x\) in an aligned witness.
The support at \(x\) and all its primary edges are present in \(G\),
since the added edge is the image of \(A_0\). Write
\(\theta:T_0\to P\) for the labelling given by the witness.
For \(j=6,7\), let \(\lambda_j\) interchange rows 0 and \(j\),
including their labels. Let \(\tau\) transpose the grid and exchange
\(a_i,b_i\) for each \(i\). Both permutations fix the additional core
vertices. To relabel \(P\), define
\[
 \phi=\begin{cases}
 \lambda_j\circ\tau,&\alpha=a_0,\\
 \lambda_j,&\alpha=b_0\text{ or }c_0 .
 \end{cases}
\]
Both operations permute the 21 triples at occupied positions.
Since \(\phi(T_0)=T_j\), the new labelling of \(P\) is
\(\theta\circ\phi^{-1}\) on \(T_j\). Every hole in \(T_0\) maps to
a hole. Indeed, it cannot map to \(A_0\), since \(\phi^{-1}(A_0)\)
contains \(b_0\) in the first case and \(a_0\) in the second.

For \(\alpha=a_0,b_0\) we have \(\phi(\alpha)=b_j\), so every old
hole through \(\alpha\) also stays a hole. The compatible partners
of \(a_0\) in \(T_0\) are the pairs \(b_i,c_i\) for \(i\ne0\).
Transposition sends these to \(a_i,w_{0i}\), the compatible partners
of \(b_0\) in \(T_0\). Row interchange sends the latter to \(a_i,w_{ji}\)
for \(i\ne0\), exactly the compatible partners of \(b_j\) in \(T_j\).
Thus all required arrows are available.

For \(\alpha=c_0\), use the same relabelling on \(P\) but assign
\(b_j\) to \(x\) separately. No hole contains \(c_0\), and \(c_0\)
has arrows to every vertex of \(T_0\).

Finally, let \(y\in I\). To obtain row 8, interchange \(b_0,b_8\)
and swap the grid vertices in rows 0 and 8 in each column where
both positions are occupied. Fix all other vertices. This sends
\(T_0\) to \(T_8\). Every hole in \(T_0\) maps to a hole, since row
0 is full and \(a_0\notin T_0\). The remaining requirements hold
because \(y\) is complete to \(P\) and its support supplies all arrows
to \(P\).
\end{proof}

\subsection{Completing an embedding}

\begin{lemma}\label{fill}
Suppose \(Z\subseteq X\sm\{x\}\) contains at least \(n/2\) retained
supports with centres in \(I\), counted by their centres.
Suppose that \(xA\) is complete to \(P\) for all but an
\(\varepsilon^{19}\)-fraction of \(A\in\binom Zi\) for each
\(0\le i\le k-1\), omitting \(i=0\) for triples.
Then \lab{6}, \lab{7} are impossible at any admissible support at \(x\).
For \(r\ge4\) and \(P_x^{\to}=P\) this also holds for \lab{8}, \lab{9}.
For triples it holds for \lab{8} if the support is ready for row 8.

Here the new vertices of an attachment must avoid \(\MM_x\cup P\).
The old private vertex in \lab{6} is arbitrary, and in \lab{7}, \lab{8}
any \(g\)-set in one of the two cliques may be used.
\end{lemma}

\newpage
\begin{proof}
Suppose attachment \lab{\(j\)} occurs. Map \(b_j\) to \(x\) and
keep the given copy of the attachment. We extend this partial
embedding to a copy of \(F\) in \(G\), mapping \(T_j\) onto \(P\).
For triples, use the two cliques as cells. For \(r\ge4\), split each
clique into two equal cells. In either case put the specified private
vertices together in the first cell. For \(r\ge4\), retain \(2T\)
reservoir vertices at \(x\) disjoint from the new vertices of the
attachment. This is possible since the attachment introduces at most
\(T+g+h+1<2T\) vertices.

\topic{Sources}
Map the vertices of \(H\) and the vertex \(c_j\) to distinct source
centres, using their entire supports. Their arrows need only reach
\(P\). For the centres in \(T_j\), follow Section~\ref{sources}.
Use a separate source for each cell, keeping the additional positions
together as specified there. When \(r\ge4\) and \(b_9\) maps into
\(P\), the new clique in \lab{9} uses one further source.

\topic{Triples}
Use the labelling for row \(j\). Delete from \(Z\) each \(z\) for
which \(xz\) fails to be complete to \(P\). By Lemma~\ref{colour}
this rules out at most \(\Delta\varepsilon^{19}n\) supports.
Choose the sources successively, avoiding all previously used vertices.
Each such vertex rules out at most \(\Delta\) choices. If \(\xi\)
is free, choose it from the unused part of the reduced \(Z\).

The external core \(A_j\) is a hole and contains no incompatible pair.
The placements therefore supply all required edges outside \(P\).
Among the edges meeting \(P\), those using a private vertex at \(x\)
are supplied by the arrows from \(x\), and the labelling supplies all
core edges in \(P+x\). The external part of every remaining edge is
a singleton or pair in the reduced \(Z\), or a pair \(xz\) with \(z\)
in that set. This includes \(c_1vz\) for \(z\in T_1\), since \(c_1\)
maps into \(P\) and \(v\) comes from a fresh source. The definition
of \(X\), \eqref{pairs} and the deletion above guarantee all these
edges. We have embedded \(F\) in \(G\), a contradiction.

\topic{Higher uniformities}
Suppose \(r\ge4\). We make the remaining choices in three steps.
The order matters because two sources may have the same reservoir,
and the choice of labels in \(P\) may depend on the sources.

\topic{Step 1. Choose the supports}
Order the cells and their vertices in each candidate support in
advance. For each source required above, draw a retained support
independently and uniformly from those contained in \(Z\) with
centre in \(I\). Each draw determines the images of all positions
assigned to that support, including any attachment vertices placed
there. These images may be dependent. The draws themselves are
independent even if their reservoirs overlap. We count a collision
as a failure and do not resample.

\topic{Step 2. Label \(P\) and choose reservoir vertices}
Map \(T_j\) bijectively onto \(P\) so that every vertex incompatible
with \(b_j\) maps into \(P_x^{\to}\). There are \(s-|R_j|\le s-18\)
such vertices for \(j=6,7\), and \(s\) for \(j=8,9\).
First choose the images of \(b_3,b_5\), both incompatible with \(b_j\).
For each of these two centres, let \(y\) be the source used for its
first cell. Choose the image of the centre in
\(P_x^{\to}\cap P_y^{\rm mark}\). Both intersections have size at
least \(s-36\ge18\), so we can choose distinct images and then complete
the bijection. The marks now supply the secondary reservoir edges
required in \lab{3} and \lab{5}.

Each of the \(r-1\) fresh external centres needs \(4T\) primary
reservoir vertices. From the appropriate sources also take \(2T\)
vertices for each of \lab{2} and \lab{4}, the full \(4T\)-set for
each of \lab{3} and \lab{5}, and \(T\) vertices for \lab{7} if its
centre lies in \(P\). Choose these sets successively from the indicated
\(N\)-sets, avoiding previously used vertices. Even if the reservoirs
all coincide, the number of vertices already used at any step is at most
\[
 (r+s)B+4(r-1)T+2T+8T+4T+T+(7g+h+5+7T)<N-4T .
\]
The last term in parentheses counts all attachment vertices, including
some already counted. Thus at least \(4T\) vertices remain available
at each step. The sources supply all edges using these reservoir
vertices, with the help of the marks for \lab{3} and \lab{5}.
No probability estimate is needed for these positions.

\topic{Step 3. Fill the free positions}
The remaining positions are the vertices of \(J\), the unassigned
reservoir vertices and the free vertices of Section~\ref{sources}.
Choose their images uniformly from \(Z\), independently of one
another and of the draws in Step 1. We make these draws even if a
collision has already occurred.

\topic{The sampling bound}
There are at least \(n/2\) candidate supports in Step 1, and by
Lemma~\ref{colour} at most \(\Delta\) contain any given vertex.
The probability that a given position receives a specified image is
therefore at most \(2\Delta/n\) in Step 1 and at most \(2/n\) in
Step 3. Since \(f\) is fixed, the total probability of a collision
between independent draws or with a fixed position is \(O(1/n)\).
The choices in Step 2 avoid all earlier positions, and the probability
that a later free draw hits any of those choices is also \(O(1/n)\).

Put \(\alpha=2^{4f}\ge2\Delta\). Let \(z_1,\ldots,z_i\) be the images
of \(i\) positions from distinct draws in Steps 1 and 3. For any family
\(\mathcal D\) of at most \(\gamma n^i\) ordered tuples, independence
gives, without conditioning on injectivity,
\begin{equation}\label{sample}
 \Pr\big((z_1,\ldots,z_i)\in\mathcal D\big)
 \le |\mathcal D|(\alpha/n)^i\le\alpha^i\gamma .
\end{equation}
We can also fix a pair of vertices determined by other draws and use
\eqref{sample} conditionally, provided the size bound holds for every
such pair. The two vertices of the pair need not be independent.

\topic{Edges still to be checked}
All remaining edges meet \(P\), since \(A_j\) is pairwise compatible,
\(j\ge6\) and \(R\subseteq T_j\). For each such edge we require its
external vertices to form an edge with \emph{every} subset of \(P\)
of the appropriate size. This simultaneous requirement allows the
bijection in Step 2 to depend on the sources without our having to
condition on it.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Core edges and arrows.}
In the families on \(Q\cup J\cup\{v\}\), including \(E_0,E_1\), the
external positions other than \(x\) come from distinct draws.
Indeed, the centres in \(H\) and \(c_j\) use separate sources, \(v\)
uses the source for the first cell at \(b_1\), and \(J\) is free.
For an arrow from a centre in \(P\), its private vertex also uses a
source separate from that of any external target other than \(x\),
and its reservoir positions are free.

An edge wholly in \(P\) is present since \(P\) is a clique. For the
other edges in this case, use Lemma~\ref{mix} with \(L=\varnothing\)
on \(V(G)\sm P\) if \(x\) is absent, and the completion hypothesis
on \(Z\) if \(x\) is present.
\item \emph{Edges with a possibly dependent pair.}
Each remaining edge consists of one point of \(P\), two points of
\(X\) and \(\ell\) further positions. Fix the pair in \(X\).
For the unchecked primary, secondary and marked edges, the pair lies
in a private set and the \(\ell\) positions are free. In \lab{8}
and \lab{9} at centres in \(P\), the pair lies in \(U+\xi\) and
\(U\), respectively, and the remaining positions are again free.

In \eqref{enlarge}, the vertices \(u\in U_1\) and \(w\in V_1\) come
from the same cell. Once we fix their images, each position from
\(H^-\) still comes from a separate source, and each position from
\(\Lambda_{b_1}\) is free. Thus in every case the \(\ell\) positions
are independent of the pair and of one another. For each pair of
distinct images we can apply \eqref{pairs} and then \eqref{sample}.
\end{enumerate}

In case \textup{(i)}, let \(i\) be the number of external positions
other than \(x\). In case \textup{(ii)}, put \(i=\ell\).
In either case the exceptional fraction is at most
\(\varepsilon^{19}\) on the relevant ground set. Where we use
Lemma~\ref{mix}, we have the stronger bound \(\varepsilon^{44}\).
Ordering the exceptional sets gives at most
\(\varepsilon^{19}i!\binom ni\le\varepsilon^{19}n^i\) bad tuples.
Restricting the draws to \(Z\) can only decrease this count.
Since \(i\le r\), we have \(\alpha^i\le\varepsilon^{-1}\).
By \eqref{sample}, the probability of a bad tuple for any fixed
edge is at most \(\varepsilon^{18}\). A union bound over at most
\(2^f\) edges, including the probability of collisions, gives a total
failure probability of at most \(2^f\varepsilon^{18}+O(1/n)<1\).
Thus \(G\) contains \(F\), a contradiction.
\end{proof}

\newpage
\section{From local supports to a partition}\label{recover}

We first apply Lemma~\ref{fill} at each \(y\in I\) with \(Z=X-y\).
By Lemma~\ref{colour} and \eqref{many}, at least \(|I|-\Delta\ge n/2\)
retained supports lie in \(Z\). Restricting the completion tests at
\(y\) to \(Z\) increases each failure fraction by a factor of at most
\(3^k\), and \(3^k\varepsilon^{20}\le\varepsilon^{19}\).
The retained support has arrows to every vertex of \(P\). For triples,
it is also ready for row 8 by Lemma~\ref{labels}. Thus we can exclude
\lab{6}--\lab{8} in all cases and \lab{9} for \(r\ge4\).

\subsection{Two consequences of the exclusions}

Let \(m_0\) be the minimum cell size, so \(m_0=d\) for triples and
\(m_0=3g\) for \(r\ge4\). For triples, \lab{9} denotes a configuration
in \(G\) consisting of a clique on the centre and \(g\) new vertices.
We will exclude it where needed without including it in \(F\).

\begin{lemma}\label{local}
Let \(\MM_a\) be an admissible support at which \lab{6}, \lab{7} are
excluded as in Lemma~\ref{fill}. Let \(K\) be a clique.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(K\) meets \(C_a\), then
\(\lvert K\sm(\MM_a\cup P)\rvert\le h-2\).
If also \(|K|\ge m_0\) and \(\LL(z;K;W)\subseteq E(G)\) for an external
\(z\) and \(|W|\ge2T-1\), then \(z\in\MM_a\). For triples, already
\(K\cap C_a\ne\varnothing\) and \(|K|\ge m_0\) imply
\(K\sm P\subseteq\MM_a\).
\item Suppose \lab{8}, \lab{9} are also excluded. If \(|K|\ge m_0\),
\(\LL(a;K;W)\subseteq E(G)\) and \(|W|\ge2T-1\), then
\(K\sm P\subseteq\MM_a\). Moreover any external \(z\notin K\cup W\cup\{a\}\)
with \(azuZ\in E(G)\) for every \(u\in K\) and \(Z\in\binom W\ell\)
belongs to \(\MM_a\).
\end{enumerate}
\end{lemma}

\begin{proof}
If \(K\) meets \(C_a\), then a vertex of \(K\cap C_a\) together with
\(h-1\) vertices of \(K\) outside \(\MM_a\cup P\) would give \lab{6}.
This proves the first bound in \textup{(i)}. If also \(|K|\ge m_0\),
at least \(m_0-s-1-(h-2)\ge2g\) vertices of \(K\) lie in \(C_a\).
Choose \(g\) of them in one cell. For \(r\ge4\), at least
\(2T-1-B-s\ge T\) vertices of \(W\) lie outside \(\MM_a\cup P\).
For triples no reservoir vertices are needed. If \(z\notin\MM_a\),
these choices give \lab{7}. For triples, any vertex of \(K\)
outside \(\MM_a\cup P\) could itself serve as \(z\).

In \textup{(ii)}, if \(K\) misses \(C_a\), then at least \(g\) of
its vertices lie outside \(\MM_a\cup P\), giving \lab{9}. Hence
we can again choose \(g\) vertices of \(K\) in one cell. Any external
vertex of \(K\) outside \(\MM_a\), or any \(z\) as in \textup{(ii)}
outside \(\MM_a\), would serve as \(\xi\) in \lab{8}, a contradiction.
\end{proof}

Choose one admissible support at each centre in a set \(S\), with
\lab{6} and \lab{7} excluded at every chosen support. For each
external vertex \(w\), put \(S_w=\{a\in S:w\in C_a\}\). We claim that
\begin{equation}\label{inc}
 S_w\cup\{w\}\subseteq\MM_a\quad(a\in S_w),\qquad |S_w|\le B-1.
\end{equation}
Indeed, fix \(a\in S_w\). For \(z\in S_w\sm\{a\}\), apply
Lemma~\ref{local}\textup{(i)} at \(a\) to the cell at \(z\) containing
\(w\) and the primary reservoir at \(z\). This gives \(z\in\MM_a\),
proving the inclusion and hence the bound on \(|S_w|\).
Since \(\sum_w|S_w|=(B-1)|S|\), at least \(|S|\) external vertices
occur as private vertices in the chosen supports.

\subsection{Adding an edge through a prescribed vertex}

First take \(S=I\) in \eqref{inc} and set
\(I^*=\{y\in I:I_y\ne\varnothing\}\).
At least \(|I|\) vertices occur as private vertices, so by \eqref{many}
we have \(n-|I^*|\le 2\cdot2^{-200f}n\). For each external \(u\) put
\[
 \Gamma(u)=\{u\}\cup\bigcup_{a\in I:\,u\in\MM_a}\MM_a .
\]
The relation \(w\in\Gamma(u)\) is symmetric, and
\(|\Gamma(u)|\le 1+B^2\) by \eqref{inc}.

For triples, we can now exclude \lab{9} at every \(y\in I^*\).
Choose \(a\in I_y\). Each of the two cells at \(y\), together with
\(y\), forms an external clique meeting \(C_a\).
By Lemma~\ref{local}\textup{(i)}, both cliques lie in \(\MM_a\),
so \(\MM_y=\MM_a\). A copy of \lab{9} at \(y\) would therefore
give \lab{6} at \(a\), since \(g=h-1\). Thus for every \(r\) we may
apply Lemma~\ref{local}\textup{(ii)} at each \(y\in I^*\).

For \(r\ge4\), no clique of order at least \(g\) contains two vertices
\(y,y'\in I^*\) with disjoint \(\Gamma\)-sets. Indeed, take
\(a\in I_y,\ a'\in I_{y'}\).
The supports at \(a,a'\) are disjoint. By Lemma~\ref{local}\textup{(i)}
at most \(h-2\) external vertices of the clique lie outside each of
these supports, so its order is at most \(s+2(h-2)<g\).

Fix an arbitrary external vertex \(x\). Set
\[
 Z=\{y\in I^*:\Gamma(y)\cap\Gamma(x)=\varnothing\}.
\]
By symmetry and the bound on \(|\Gamma(u)|\), this removes only
\(O(1)\) vertices from \(I^*\). Thus \(|Z|\ge n/2\), and at least
\(|I|-\Delta(n-|Z|)\ge n/2\) supports with centres in \(I\) lie
entirely in \(Z\). For all but an \(\varepsilon^{90}\)-fraction of
\(Y\in\binom Zk\), the sets \(\Gamma(u)\) for \(u\in xY\) are pairwise
disjoint and \(N_G(Y)=P\). The first condition fails with probability
\(O(1/n)\), and the second with probability at most
\(3^k\varepsilon^{94}\) by \eqref{common}.

\begin{lemma}\label{force}
For every such \(Y\), the edge \(xY\) is missing and every witness is aligned.
\end{lemma}

\begin{proof}
Since \(N_G(Y)=P\) and \(x\notin P\), we have \(xY\notin E(G)\).
Fix a witness and let \(e\) be the preimage of \(xY\). We identify
vertices with their images when convenient. The face mapping to \(Y\)
has codegree at most \(s+1\) in \(F\), so \(e\) cannot lie in any
of the specified cliques. We rule out all remaining possibilities
except \(E_0\).

\topic{An incompatible pair in the core}
For \(r\ge4\), consider an edge in \(Q\cup J\cup\{v\}\) containing
an incompatible pair. For \(r=3\), consider either a core edge other
than \(E_0\) or a triple \(c_1vz\) with \(z\in T_1\).
Choose an incompatible pair, taking \(c_1z\) in the last case.
At least one end maps to a vertex \(y\in Y\). Let \(K\) be any cell
at that end and \(W\) its primary reservoir. The clique on \(K\),
the family \(\LL(y;K;W)\) and the arrow to the other end all survive.
Indeed, the clique omits \(y\). For \(r\ge4\) the other two families
use the primary reservoir, which \(e\) avoids. For triples they use a
private vertex of the chosen end. Neither a core triple nor \(c_1vz\)
uses such a vertex, since \(v\) is private at \(b_1\) and \(z\in T_1\).
Lemma~\ref{local}\textup{(ii)} places the other end in the retained
\(\MM_y\subseteq\Gamma(y)\), a contradiction.

\topic{A centre and one of its own private vertices}
Suppose \(e\) contains such a pair, with images \(t,u\), respectively.
The cell \(K\) containing \(u\) remains a clique in \(G\), since
it omits \(t\). We can also retain the entire family
\(\LL(t;K;W)\) by removing at most one vertex from the primary
reservoir. For \(r\ge4\), if the added edge belongs to this family,
remove one vertex of its \(\ell\)-set. For triples, \(K+t\) is a
clique of order at least \(d+1\) in \(F\). Every pair in it has
codegree at least \(d-1>s+1\), so \(e\) cannot lie in this clique
and no deletion is needed.

In either case the remaining reservoir \(W\) satisfies \(|W|\ge2T-1\).
If \(t\in Y\), Lemma~\ref{local}\textup{(ii)} at the retained support
of \(t\) gives \(u\in\Gamma(t)\). Otherwise \(u\in Y\), and
part \textup{(i)} at any \(a\in I_u\) gives
\(t\in\MM_a\subseteq\Gamma(u)\). Both conclusions contradict the
pairwise disjointness of the \(\Gamma\)-sets.
This covers \(E_1\), all arrows, all primary edges and \lab{8},
as well as \eqref{enlarge} and the secondary families when \(r\ge4\).

\topic{The remaining families}
For triples there are no further cases, since \lab{6} and \lab{7}
contribute only clique edges. Suppose \(r\ge4\). In a marked family
or an attachment \lab{2}--\lab{5}, \lab{7} or \lab{9}, the proof of
Lemma~\ref{check} shows that only deletion of the first vertex of an
edge of \(\LL\) can leave a face of codegree at most \(s+1\).
That vertex must therefore map to \(x\), and the pair maps into
\(Y\). Except in \lab{2} and \lab{3}, the pair lies in a clique of
order at least \(g\) that omits \(x\), contrary to the choice of \(Y\).

In \lab{2} and \lab{3}, at least one vertex of the pair, say \(y\),
belongs to the new clique \(U\) of order \(3g\). As before, deleting
at most one reservoir vertex leaves \(\LL(x;U;W)\) intact with
\(|W|\ge2T-1\). Lemma~\ref{local}\textup{(i)} at any \(a\in I_y\)
gives \(x\in\Gamma(y)\), again a contradiction.

Thus \(e=E_0\). The \(s\) vertices of \(T_0\) extend the face mapping
to \(Y\) and hence map onto \(P\).
\end{proof}

\newpage
\subsection{The partition}

Fix a witness as in Lemma~\ref{force}. For triples, its support at
\(x\) is admissible by Lemma~\ref{labels}. For \(r\ge4\), each centre
in \(A_0\) has two \(d\)-vertex cells, at least \(4T\) primary
reservoir vertices and arrows to every vertex of \(R\), where
\(|R|=s-18\). All the required edges survive, and only \(T_0\)
maps into \(P\). Thus in both cases \(x\) has an admissible support.

Moreover, Lemma~\ref{force} gives an aligned witness for all but
an \(\varepsilon^{90}\)-fraction of \(Y\in\binom Zk\). We can therefore
apply Lemma~\ref{mix} with \(L=\{x\}\) to obtain the completion
hypothesis of Lemma~\ref{fill}. It follows that \lab{6} and \lab{7}
are excluded at \emph{every} admissible support at \(x\).

Since \(x\) was arbitrary, we may choose one admissible support at
each external vertex. Take \(S=V(G)\sm P\) in \eqref{inc}. Summing
over \(w\in S\) gives
\[
 (B-1)|S|=\sum_{w\in S}|S_w|\le(B-1)|S|.
\]
Equality holds throughout, so \(|S_w|=B-1\) for every \(w\in S\).
The inclusion in \eqref{inc} is therefore an equality whenever
\(w\in C_a\), giving \(S_w\cup\{w\}=\MM_a\).

Fix \(a\) and choose distinct \(w,w'\in C_a\). Each centre in
\(S_w\) has support \(S_w\cup\{w\}=\MM_a\), and the same holds
for \(S_{w'}\). Since \(S_w\cup S_{w'}=\MM_a\), every vertex of
\(\MM_a\) has support \(\MM_a\). The distinct supports thus partition
\(S\) into sets of size \(B\). Hence \(B\mid n-s\), proving
\eqref{eq:gap} and completing the proof of Theorem~\ref{main}.

\topic{Uniqueness}
For every sufficiently large \(F\)-saturated \(G\) with
\(e(G)\le(s/k!+\delta)n^k\), more than half of all faces have
neighbourhood \(P\), so \(P\) is unique. At any \(x\notin P\), two
admissible supports must have the same vertex set. Otherwise, changing
only the support at \(x\) would change \(|S_w|\) for some \(w\),
although every choice gives \(|S_w|=B-1\). Thus \(G\) determines
the partition. This conclusion leaves the cells and the edges between
blocks unspecified.

\end{document}